\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=2.7cm]{geometry}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{xcolor}
\definecolor{ink}{RGB}{25,55,110}
\definecolor{asc}{RGB}{35,85,165}
\definecolor{desc}{RGB}{200,55,35}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={Further bounds for Schur-like numbers},
  pdfauthor={Tomasz Kosciuszko}]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\crefname{question}{Question}{Questions}

\newcommand{\Eq}{\mathcal{E}}
\newcommand{\Dt}{\mathcal{D}_t}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\eu}{\mathrm{e}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Gone}{G^{(1)}}
\newcommand{\Gt}{G^{(t)}}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]

\title{\bfseries Further bounds for Schur-like numbers}
\author{Tomasz Ko\'sciuszko}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study how long an interval must be before every colouring with $k$ colours
contains a monochromatic equality between two sums of different lengths.
If the shorter sum has $b$ terms, the required length is at most $(k!)^{1/b}$
times a factor exponential in $k$. The exponent depends only on the shorter
sum. This improves the previously known exponent when the shorter sum has
at least two terms and the lengths differ by at least two. For consecutive
lengths we sharpen the subexponential term in the upper bound. The proof
combines a rotation of the vertex order with a weighted count of walks,
and gives a bound even when the equation depends on the colour.

We also study $x+y=z+t(u-v)$ for integer dilations $t\ge2$. Comparing the
colours of differences at two scales gives a bound that, for every fixed
dilation, is smaller than $k!$ by a factor of $k^{\sqrt{k}/250}$ up to a
constant. We construct examples showing that even a radius-two ball in
one colour can have arbitrarily small independence ratio.
\end{abstract}

\smallskip
\noindent{\small\textbf{MSC 2020:} 05D10, 11B75, 05C55.\quad
}

\section{Introduction}\label{sec:intro}

\subsection{Schur's theorem and Schur-like numbers}

In 1916 Schur~\cite{Sc} proved that for every $k$, every colouring of
$[N]=\{1,\dots,N\}$ with $k$ colours contains a monochromatic solution of
$x+y=z$, provided $N$ is large enough. The proof is short. Colour every pair
$\{x,y\}$ of elements of $\{0,1,\dots,N\}$ by the colour of $\abs{x-y}$. A
monochromatic triangle $x<y<z$ then gives the monochromatic solution
$(y-x)+(z-y)=z-x$. To find one, take a vertex $v$ and a colour $c$ that occurs
most often at $v$. The colour-$c$ neighbourhood of $v$ contains at least a
$1/k$ fraction of the other vertices. It spans no edge of colour $c$, since such
an edge would close a triangle. So it is coloured with $k-1$ colours, and one can
iterate. This shows that $N=\lfloor\eu\,k!\rfloor$ suffices. More than a century
later the best upper bound is still of the form $(\eu-1/6)\,k!$, while the best
lower bounds are exponential in $k$ (see~\cite{HLPP,MMPZ} for references).
Whether the truth is exponential is a well-known open problem, closely tied to
Erd\H{o}s's question on the multicolour Ramsey numbers of the triangle.

Rado~\cite{Ra} characterised the linear equations $\sum_i\alpha_ix_i=0$ that
have a monochromatic solution in every finite colouring of~$\N$. These are the
equations in which some nonempty set of coefficients sums to zero. For such an
equation $\Eq$ and $k\ge1$, let $S(\Eq;k)$ be the least $N$ such that every
$k$-colouring of $[N]$ contains a monochromatic solution of~$\Eq$. Throughout,
the variables of a solution need not be distinct. Cwalina and Schoen~\cite{CS}
proved that $S(\Eq;k)\le\exp(O(k^4\log^4k))$ for every partition regular
equation $\Eq$. For equations of the form $ax-ay=bz$, Sanders~\cite{Sa} recently
obtained $\exp(k^{2+o(1)})$.

This paper is mainly about the equations
\begin{equation}\label{eq:Eab}
 \Eq_{a,b}\colon\qquad x_1+\dots+x_a=y_1+\dots+y_b\qquad(a>b\ge1)
\end{equation}
and their Rado numbers $S_{a,b}(k)=S(\Eq_{a,b};k)$. As in~\cite{CS,HLPP}, we
call these \emph{Schur-like numbers}. Schur's theorem is the
case $(a,b)=(2,1)$. For these equations much better bounds are known, because
they have a transparent combinatorial meaning. In the colouring of pairs
described above, a monochromatic solution of $\Eq_{a,b}$ comes from a
monochromatic closed walk that goes up $a$ times and down $b$ times
(\cref{lem:arith}). We summarise what was known.

\begin{itemize}[leftmargin=1.4em]
\item For $b=1$, Irving~\cite{Ir} proved in 1973 that
 $S_{a,1}(k)\le\lfloor(a-1)^k\,k!\,\eu^{1/(a-1)}\rfloor$. He split a
 monochromatic neighbourhood according to the longest increasing monochromatic
 path ending at each vertex.
\item Cwalina and Schoen~\cite{CS} were the first to beat the factorial: they
 proved $S_{3,2}(k)\le k!\,k^{-c\log k/\log\log k}$. In~\cite{Ko}, a lemma of
 Shearer~\cite{Sh} was used to reach the order $\sqrt{k!}$, up to an
 exponential factor.
\item Axenovich, Cames van Batenburg, Janzer, Michel and
 Rundstr\"om~\cite{ACJMR} bounded the $k$-colour Ramsey number of the odd cycle
 $C_{2\ell+1}$ by $(k!)^{1/\ell}$ times an exponential factor. Their key tool is
 a weighting argument. It exploits a fact from~\cite{EFRS}: in a graph without
 $C_{2\ell+1}$, balls of radius $\ell$ have bounded chromatic number. Miyazaki,
 Mulrenin, Pohoata and Zheng~\cite{MMPZ} brought this method to Schur-like
 numbers and proved $S_{m+1,m}(k)\le(2m+1)^k(k!)^{1/m}+1$. Hegde, Lott, Petridis
 and Ponagandla~\cite{HLPP} refined this to
 \begin{equation}\label{eq:HLPP}
  S_{m+1,m}(k)\le\prod_{q=1}^k\bigl(1+2q^{1/m}\bigr)=\bigl(2+o(1)\bigr)^k(k!)^{1/m}.
 \end{equation}
\item A solution of $\Eq_{s+1,s}$ gives a solution of $\Eq_{a,b}$: repeat every
 variable $d=a-b$ times, and add $b-sd$ equal terms to both sides. This works as
 long as $sd\le b$. So for $a\le2b$, \eqref{eq:HLPP} applies with
 $m=\lfloor b/d\rfloor$, and the exponent of $k!$ is
 $1/\lfloor b/d\rfloor$~\cite[Corollary~1.2]{MMPZ}. This is smaller than one
 only for $a\le3b/2$. For $3b/2<a\le2b$ we have $m=1$, and the reduction is to
 Schur's theorem itself. For $a>2b$ there is no such reduction. Padding
 $\Eq_{d+1,1}$ instead and applying Irving's theorem gives
 $S_{a,b}(k)\le\lfloor d^k\,k!\,\eu^{1/d}\rfloor$, which is again of factorial
 order.
\end{itemize}

\subsection{The main result}

\begin{theorem}\label{thm:main}
Let $a>b\ge1$ be integers, and put $d=a-b$ and $C=d\,2^{1-1/b}$. For every
$k\ge1$,
\begin{equation}\label{eq:product}
 S_{a,b}(k)\le(d+1)\prod_{q=2}^k\bigl(1+Cq^{1/b}\bigr).
\end{equation}
Moreover, for fixed $a$ and $b\ge2$, as $k\to\infty$,
\begin{equation}\label{eq:asymp}
 S_{a,b}(k)\le C^k(k!)^{1/b}\exp\Bigl(\frac{k^{1-1/b}}{C}+O\bigl(1+k^{1-2/b}\bigr)\Bigr).
\end{equation}
\end{theorem}

Thus the exponent of $k!$ is $1/b$ for every $a>b$. It depends only on the
shorter side of the equation.

\begin{corollary}\label{cor:32}
$S_{3,2}(k)\le2^{k/2}\sqrt{k!}\,\exp\bigl(\sqrt{k/2}+O(1)\bigr)$.
\end{corollary}

We compare \cref{thm:main} with the earlier bounds; see also \cref{tab:compare}.
\begin{itemize}[leftmargin=1.4em]
\item For $b=1$, a slightly sharper form of our argument gives Irving's bound
 $\lfloor d^k\,k!\,\eu^{1/d}\rfloor$ exactly, and for $(a,b)=(2,1)$ Schur's
 bound $\lfloor\eu\,k!\rfloor$ (\cref{sec:sharp}). So \cref{thm:main}
 interpolates between Irving's theorem and the odd-cycle method.
\item For $a=b+1$, the constant $2$ in~\eqref{eq:HLPP} becomes $2^{1-1/b}$. For
 $(3,2)$ the factor $2^k$ becomes $2^{k/2}$. The closing remark of~\cite{HLPP}
 already gives this constant. Using more careful bookkeeping and known values of
 small Schur numbers, it states the bound
 $5\prod_{q=3}^k(1+2^{1-1/b}q^{1/b})$, which is slightly smaller than the finite
 product~\eqref{eq:product}, equal to $6\prod_{q=3}^k(1+2^{1-1/b}q^{1/b})$ when
 $a=b+1$. For $a=b+1$ our gain lies in the second-order term
 of~\eqref{eq:asymp}. That product is
 $C^k(k!)^{1/b}\exp\bigl((\frac b{b-1}+o(1))\,k^{1-1/b}/C\bigr)$, so the bound
 \eqref{eq:asymp} is smaller by a factor
 $\exp\bigl((\frac1{b-1}+o(1))\,k^{1-1/b}/C\bigr)$. For $(3,2)$ it replaces
 $\eu^{\sqrt{2k}}$ by $\eu^{\sqrt{k/2}}$, up to lower-order factors. Here the
 constant comes from a rotation of the order (\cref{sec:ideas}).
\item For $b\ge2$ and $d\ge2$ the exponent of $k!$ improves to $1/b$, from
 $1/\lfloor b/d\rfloor$ if $a\le3b/2$ and from $1$ if $a>3b/2$. For the example
 $(a,b)=(12,9)$ of~\cite{MMPZ} it drops from $1/3$ to $1/9$. For $b\ge2$ and
 $a>3b/2$ these seem to be the first bounds of the form $(k!)^{1-c}$. For
 instance,
 $S_{5,3}(k)\le(2^{5/3}+o(1))^k(k!)^{1/3}$ and
 $S_{5,2}(k)\le(3\sqrt2)^k\sqrt{k!}\,\exp\bigl(\sqrt{k/2}/3+O(1)\bigr)$.
\end{itemize}
In the other direction, $S_{a,b}(k)$ grows at least exponentially. For instance,
colouring each integer by its $2$-adic valuation shows that
$S_{b+1,b}(k)\ge2^k$~\cite{MMPZ}.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lll@{}}
\toprule
$(a,b)$ & previous upper bound & \cref{thm:main}\\
\midrule
$(a,1)$ & $\lfloor\eu^{1/d}\,d^k\,k!\rfloor$~\cite{Ir} & the same (\cref{sec:sharp})\\
$(3,2)$ & $(2+o(1))^k\,(k!)^{1/2}$~\cite{HLPP}${}^{\ast}$ & $(\sqrt2+o(1))^k\,(k!)^{1/2}$\\
$(4,3)$ & $(2+o(1))^k\,(k!)^{1/3}$~\cite{HLPP}${}^{\ast}$ & $(2^{2/3}+o(1))^k\,(k!)^{1/3}$\\
$(12,9)$ & $(2+o(1))^k\,(k!)^{1/3}$~\cite{HLPP,MMPZ}${}^{\ast}$ &$(3\cdot2^{8/9}+o(1))^k\,(k!)^{1/9}$\\
$(5,3)$ & $\eu\,k!$~\cite{Sc} & $(2^{5/3}+o(1))^k\,(k!)^{1/3}$\\
$(5,2)$ & $\eu^{1/3}\,3^k\,k!$~\cite{Ir} & $(3\sqrt2+o(1))^k\,(k!)^{1/2}$\\
\midrule
$b<a\le3b/2$ & $(2+o(1))^k\,(k!)^{1/\lfloor b/d\rfloor}$~\cite{HLPP,MMPZ}${}^{\ast}$ &$(d\,2^{1-1/b}+o(1))^k\,(k!)^{1/b}$\\
$a>3b/2$ & $\eu^{O(k)}\,k!$~\cite{Ir,Sc} & $(d\,2^{1-1/b}+o(1))^k\,(k!)^{1/b}$\\
\bottomrule
\end{tabular}
\caption{Upper bounds for $S_{a,b}(k)$, where $d=a-b$. The previous bounds are the
best we are aware of. Those for $a\le2b$ follow from the case $a=b+1$ by
padding~\cite[Corollary~1.2]{MMPZ}; for $(5,3)$ that case is Schur's theorem.
Those marked~\cite{Ir} follow from Irving's theorem by padding.
${}^{\ast}$The closing remark of~\cite{HLPP} gives
$5\prod_{q=3}^k(1+2^{1-1/b}q^{1/b})$ for $a=b+1$, hence the base $2^{1-1/b}$, and
$2^{1-1/m}$ with $m=\lfloor b/d\rfloor$ after padding; see the comparison after
\cref{cor:32}.}
\label{tab:compare}
\end{table}

\subsection{Different equations in different colours}

The argument handles one colour at a time, so each colour may avoid its own
equation.

\begin{theorem}\label{thm:mixed}
Let $k\ge1$, and for each colour $c\in[k]$ let $a_c>b_c\ge1$ be integers and
$d_c=a_c-b_c$. Put $\rho_c(1)=1+d_c$ and
$\rho_c(q)=1+d_c\,2^{1-1/b_c}q^{1/b_c}$ for $q\ge2$. Let $\varphi\colon[N]\to[k]$
be a colouring such that, for every $c$, the class $\varphi^{-1}(c)$ contains no
solution of $\Eq_{a_c,b_c}$. Then
\[
 N+1\le\max_{\pi}\ \prod_{q=1}^k\rho_{\pi(q)}(q),
\]
where the maximum is over all permutations $\pi$ of $[k]$.
\end{theorem}

When all the pairs $(a_c,b_c)$ coincide, this is~\eqref{eq:product}. As an
example, suppose that $s$ colours are sum-free and the other $k-s$ avoid
$x_1+x_2+x_3=y_1+y_2$. The ratio $(1+q)/(1+\sqrt{2q})$ increases with $q$. So the
maximum is attained by giving the sum-free colours the largest indices, and
\[
 N+1\le(k+1)^s\,2^{(k-s)/2}\sqrt{(k-s)!}\,\eu^{O(\sqrt k)}.
\]
Each sum-free colour costs a factor of at most $k+1$. Each colour avoiding
$x_1+x_2+x_3=y_1+y_2$ costs only about $\sqrt{2k}$.

\subsection{Beyond closed walks}

Equations with coefficients other than $\pm1$ are not described by closed walks.
As a test case, for an integer $t$ consider
\[
 \Dt\colon\qquad x+y=z+t(u-v).
\]
For $t=1$ this is $x+y+v=z+u$, that is, $\Eq_{3,2}$. Putting $u=v$ shows that a
colour class avoiding $\Dt$ is sum-free. So Schur's theorem gives
$S(\Dt;k)\le\lfloor\eu\,k!\rfloor$, and for $t\ge2$ we are not aware of a better
bound.

\begin{theorem}\label{thm:dilation}
There is an absolute constant $k_0$ with the following property. For all
integers $t\ge2$ and $k\ge k_0$, every $k$-colouring of $[N]$ with
$N\ge t\cdot k!\cdot k^{-\sqrt k/250}$ contains a monochromatic solution of
$x+y=z+t(u-v)$.
\end{theorem}

This saving is much larger than the Cwalina--Schoen saving for $\Eq_{3,2}$, but
it is far from a power of $k!$. The reason lies in the local structure. For
$A\subseteq\Z_{>0}$ and $X\subseteq\Z$, let $G_A[X]$ be the \emph{distance
graph} on $X$, in which $x$ and $y$ are adjacent whenever $\abs{x-y}\in A$. If
$A$ avoids $\Eq_{a,b}$, then in every distance graph $G_A[X]$ the ball of radius
$b$ around a vertex is covered by at most $1+d\,b(b+1)/2$ independent sets
(\cref{sec:walks}). For $\Eq_{3,2}$, four independent sets cover the ball of
radius two. The bounds of order $(k!)^{1/b}$, here and
in~\cite{ACJMR,MMPZ,HLPP}, rest on local information of this kind about a single
colour. For $\Dt$ such information is not available beyond distance one. A class
avoiding $\Dt$ is sum-free, so its neighbourhoods are independent, but at
distance two anything can happen.

\begin{proposition}\label{prop:obstruction}
For every integer $t\ge2$ and every $\delta>0$ there exist $N$, a set
$A\subseteq[N]$ and a set $X\subseteq\{0,1,\dots,N\}$ with the following
properties. $A$ contains no solution of $x+y=z+t(u-v)$ and no solution of
$x+y+2z=u+v$. The distance graph $G_A[X]$ has a vertex at distance at most two
from all other vertices, and $\alpha(G_A[X])<\delta\abs X$.
\end{proposition}

So the method behind \cref{thm:main} does not apply to $\Dt$. Our proof of
\cref{thm:dilation} views each colour class at two scales instead
(\cref{sec:ideas}).

\subsection{The ideas}\label{sec:ideas}

\paragraph{Why the cost is $q^{1/b}$.}
Schur's argument removes one colour at a time. Colour $c$ is removed by passing
to $N_c(v)$, the colour-$c$ neighbourhood of a vertex $v$. This costs a factor
of about $q$, the number of colours still present, since $N_c(v)$ may contain
only a $1/q$ fraction of the vertices. Irving observed that for $\Eq_{a,1}$, if
$v$ is the largest vertex, then $N_c(v)$ contains no increasing colour-$c$ path
with $a-1$ edges. Labelling each vertex by the length of the longest such path
ending there splits $N_c(v)$ into $a-1$ sets without colour~$c$.

The weighting method of~\cite{ACJMR} looks further from $v$. Every vertex
receives a weight, which grows by a factor $R$ whenever the vertex loses a
colour, and one studies a minimal counterexample. Deleting everything outside a
set without colour $c$ shows that such a set weighs at most about $1/R$.
Deleting its colour-$c$ neighbourhood instead shows that this neighbourhood
weighs about $R$ times as much as the set. Now suppose that the colour-$c$ ball
of radius $b$ around $v$ is covered by boundedly many sets without colour~$c$.
Then the weight grows by a factor of order $R$ with each step away from $v$. It
starts from about $1/q$ at $N_c(v)$ and must stay below about $1/R$, which forces
$R^b\lesssim q$. So a factor $R$ slightly larger than $q^{1/b}$ already rules
out a counterexample, and colour $c$ costs only about $q^{1/b}$.

\paragraph{Closed walks.}
The structure at radius $b$ comes from closed walks. Fix $v$ and $c$, and let
$Z_{i,j}$ be the set of endpoints of colour-$c$ walks from $v$ with $i$ steps, of
which $j$ are ascents. Suppose two vertices of $Z_{i,j}$ are joined by an
increasing colour-$c$ path with $d=a-b$ edges. Walk out to the first one, along
the path, and back from the last one. This gives a closed walk with $i+d$ ascents
and $i$ descents. If $i\le b$, adding $b-i$ round trips along an edge at $v$
gives $a$ ascents and $b$ descents, that is, a monochromatic solution of
$\Eq_{a,b}$. So each $Z_{i,j}$ with $i\le b$ splits into $d$ sets without
colour~$c$, by Irving's labelling (\cref{lem:layers}). This works for every
$a>b$, and it gives the exponent $1/b$.

\paragraph{Rotating the order.}
The constant $2^{1-1/b}$ comes from one more observation. The set $N_c(v)$ splits
into $Z_{1,0}$ and $Z_{1,1}$, according to whether the first step goes down or
up. Following only one half would lose a factor $2$ already at the first step.
However, the numbers of ascents and descents of a closed walk do not change when
the order of the vertices is rotated, that is, when the smallest vertex is moved
to the top (\cref{lem:rotation} and \cref{fig:walks}). For cycles in cyclically
ordered digraphs this invariance is known~\cite[p.~520]{Se}. What matters here is
when it is applied: the root $v$ is first chosen by its palette, and only then
is the order rotated, so we may assume that $v$ is the largest vertex. Then every first step goes down,
$N_c(v)=Z_{1,0}$, and a factor $2$ is lost only at each of the remaining $b-1$
steps.

\paragraph{Two scales.}
By \cref{prop:obstruction}, for $\Dt$ a single colour class has no useful
structure at distance two. Instead we view each pair $x<y$ of elements of $\{0,1,\dots,\lfloor N/t\rfloor\}$ at two scales: it
carries the colour of $y-x$ and the colour of $t(y-x)$. A class $A$ avoiding
$\Dt$ misses $(A-A)+t\cdot(A-A)$, and this links the two scales. If $A$ occurs on
many pairs at scale $1$, then the pairs of colour $A$ at scale $t$ have a large
independent set (\cref{lem:twoscales}). So $A$ can be removed at scale $t$ at a
cost of $O(\sqrt k)$ rather than~$k$. A colour that has already disappeared at
scale $t$, but is still present at scale $1$, is removed by Schur's argument. This
costs a factor proportional to the number of such colours, and a simple
potential function keeps that number below $\sqrt k/100$.

\paragraph{Integers versus graphs.}
Most of the argument concerns edge-coloured complete graphs on an ordered vertex
set. In \cref{thm:main,thm:mixed} the integers enter only through
\cref{lem:arith}, which uses that the steps of a closed walk sum to zero. After
that, the proof never uses that the colour of a pair $\{x,y\}$ depends only on
$y-x$. It could not use this anyway, since the induction passes to induced
subgraphs, which are no longer difference colourings. So
\cref{sec:weights,sec:proofs} bound the number of vertices of every ordered
complete graph, edge-coloured with $k$ colours, in which no closed walk of
colour $c$ has $a_c$ ascents and $b_c$ descents. The proof of
\cref{thm:dilation} translates in the same way. There, $(j+A)\cap X$ is the set
of neighbours of $j$ above $j$ in the scale-$1$ graph of colour $A$. Each
independence statement in the proof of \cref{lem:twoscales} excludes a
monochromatic closed walk that mixes the two scales: it has one ascent and one
descent at scale~$1$, and at scale~$t$ either one step or three steps that do
not all go in the same direction. Multiplying the zero sum of such a walk by $t$
gives a solution of $\Dt$. The integers are needed only to produce the two
colourings, through the dilation $x\mapsto tx$, and for
\cref{prop:obstruction}. The graph analogue of the latter is trivial, because
in graph terms a single colour class at a single scale only has to be
triangle-free. Its content is that a set of integers can realise a graph of
girth five as a distance graph without creating any further relation.

What graph theory cannot reproduce is an exponential upper bound. For
$(a,b)=(2,1)$ the closed walks in question are exactly the monochromatic
triangles, so the graph analogue of $S_{2,1}(k)$ is $R_k(C_3)-1$, where $R_k(C_3)$
is the $k$-colour Ramsey number of the triangle. Recently it was shown that
$R_k(C_3)\ge k^{k/3-o(k)}$, a result found by OpenAI (see~\cite{St}). For Schur
numbers, only exponential lower bounds are known. More generally, let $a+b=2p+1$
be odd. A colouring in which no colour class contains an odd cycle of length at
most $a+b$ has no monochromatic closed walk of length $a+b$ at all. So
by~\cite{St} the graph analogue of $S_{a,b}(k)$ is at least
$(\log^{(p-1)}k)^{k/3-o(k)}$, where $\log^{(p-1)}$ is the $(p-1)$-fold iterated
logarithm. Hence any bound of the form $S_{a,b}(k)\le C^k$ must use the additive
structure beyond \cref{lem:arith}.

\paragraph{Organisation.}
\Cref{sec:walks} sets up closed walks and proves the layering lemma.
\Cref{sec:weights} contains the weighted induction. \Cref{thm:main,thm:mixed}
are proved in \cref{sec:proofs}, \cref{thm:dilation} in \cref{sec:dilation} and
\cref{prop:obstruction} in \cref{sec:obstruction}.

\section{Closed walks and rotations}\label{sec:walks}

Throughout this section, $V$ is a finite set with a linear order $<$, and the
edges of the complete graph on $V$ are coloured. A \emph{walk} is a sequence
$x_0,x_1,\dots,x_\ell$ of vertices with $x_{s-1}\ne x_s$ for all $s$. Vertices
and edges may repeat. Its \emph{steps} are $x_{s-1}\to x_s$, and a step is an
\emph{ascent} if $x_{s-1}<x_s$ and a \emph{descent} otherwise. A walk is
\emph{closed} if $x_\ell=x_0$, and it has \emph{colour $c$} if all its edges
$x_{s-1}x_s$ have colour~$c$. For a set $U$ of vertices, $N_c(U)$ is the set of
vertices joined to some vertex of $U$ by an edge of colour $c$, and
$N_c(x)=N_c(\{x\})$. A set is \emph{$c$-free} if it spans no edge of colour~$c$.

To every colour $c$ we attach integers $a_c>b_c\ge1$, and we put
$d_c=a_c-b_c$. The colouring is \emph{admissible} if, for every colour $c$, there
is no closed walk of colour $c$ with exactly $a_c$ ascents and $b_c$ descents.

The link with arithmetic is the \emph{difference colouring}. Given
$\varphi\colon[N]\to[k]$, colour each pair $\{x,y\}$ of distinct elements of
$\{0,1,\dots,N\}$ by $\varphi(\abs{x-y})$, and order $\{0,1,\dots,N\}$ as usual.

\begin{lemma}\label{lem:arith}
Suppose that for every colour $c$ the class $\varphi^{-1}(c)$ contains no solution
of $\Eq_{a_c,b_c}$. Then the difference colouring is admissible.
\end{lemma}

\begin{proof}
Let $x_0,\dots,x_\ell=x_0$ be a closed walk of colour $c$ with $a_c$ ascents and
$b_c$ descents. Every step has length $\abs{x_s-x_{s-1}}\in\varphi^{-1}(c)$. The
sum of $x_s-x_{s-1}$ over the walk is zero, so the lengths of the $a_c$ ascents
have the same sum as the lengths of the $b_c$ descents. This is a solution of
$\Eq_{a_c,b_c}$ in $\varphi^{-1}(c)$.
\end{proof}

A linear order induces a cyclic order. Two linear orders that induce the same
cyclic order are \emph{rotations} of each other: one is obtained from the other
by moving an initial segment to the end.

\begin{lemma}[Rotation]\label{lem:rotation}
Place the vertices on a circle, clockwise in increasing order, and draw each step
$x\to y$ of a closed walk as the clockwise arc from $x$ to $y$. Then the number of
descents of the walk equals the number of full turns made by the resulting
closed curve. In particular, the numbers of ascents and descents of a closed walk
depend only on the cyclic order of $V$. Consequently, admissibility is preserved
under rotations of the order, and under passing to a subset of $V$ with the
induced order and colouring.
\end{lemma}

\begin{proof}
Choose a point $g$ on the circle, the \emph{gap}, strictly between the largest
and the smallest vertex. The clockwise arc from $x$ to $y$ passes $g$ if and only
if $y<x$, that is, if and only if the step is a descent. It passes $g$ at most
once. The curve of a closed walk moves clockwise and returns to its starting
vertex after some number $w$ of full turns. So it passes $g$ exactly $w$ times,
and the number of descents is~$w$. Rotating the order moves the gap to another
position between two consecutive vertices. The curve passes that position $w$
times as well. So the number of descents is unchanged, and so is the number of
ascents, which is the length of the walk minus~$w$. The last assertion is clear,
since a closed walk in a subset of $V$ is a closed walk in~$V$.
\end{proof}

For circuits in a cyclically ordered digraph this is the observation
of~\cite[p.~520]{Se}: the winding of a circuit equals its number of backward arcs
in every opening of the cyclic order. There it is traced back to the work of
Bessy and Thomass\'e on Gallai's conjecture. The proof above is the same for
closed walks.

\begin{figure}[t]
\centering
\begin{minipage}[c]{0.47\textwidth}
\centering
\begin{tikzpicture}[scale=1.02,declare function={rr(\x)=1.0+0.62*(90-\x)/720;}]
 \foreach \i in {1,...,6} {
   \pgfmathsetmacro{\ang}{90-60*(\i-1)}
   \draw[black!22] (\ang:0.3) -- (\ang:1.78);
   \node[font=\small] at (\ang:2.0) {$\i$};
 }
 \draw[desc,dashed,thick] (120:0.3) -- (120:1.85);
 \node[desc,font=\footnotesize] at (120:2.17) {gap};
 \draw[asc,thick,-{Stealth[length=2.2mm]}]
   plot[domain=90:-88,samples=70,smooth,variable=\t] (\t:{rr(\t)});
 \draw[desc,thick,-{Stealth[length=2.2mm]}]
   plot[domain=-90:-328,samples=90,smooth,variable=\t] (\t:{rr(\t)});
 \draw[asc,thick,-{Stealth[length=2.2mm]}]
   plot[domain=-330:-508,samples=70,smooth,variable=\t] (\t:{rr(\t)});
 \draw[desc,thick,-{Stealth[length=2.2mm]}]
   plot[domain=-510:-628,samples=50,smooth,variable=\t] (\t:{rr(\t)});
 \foreach \t in {90,-90,-330,-510,-630} \fill (\t:{rr(\t)}) circle (1.5pt);
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{0.5\textwidth}
\centering
\begin{tikzpicture}[x=1.12cm,y=0.9cm]
 \node (v) at (0,0) {$v$};
 \foreach \i in {1,...,4} {
   \pgfmathtruncatemacro{\jm}{\i-1}
   \foreach \j in {0,...,\jm} {
     \node[font=\small] (z\i\j) at ({\j-(\i-1)/2},-\i) {$Z_{\i,\j}$};
   }
   \node[black!50,font=\footnotesize,anchor=east] at (-2.05,-\i) {$i=\i$};
 }
 \foreach \i in {1,2,3} {
   \pgfmathtruncatemacro{\jm}{\i-1}
   \pgfmathtruncatemacro{\ip}{\i+1}
   \foreach \j in {0,...,\jm} {
     \pgfmathtruncatemacro{\jp}{\j+1}
     \draw[-{Stealth},black!30] (z\i\j) -- (z\ip\j);
     \draw[-{Stealth},black!30] (z\i\j) -- (z\ip\jp);
   }
 }
 \draw[-{Stealth},very thick,ink] (v) -- (z10);
 \draw[-{Stealth},very thick,ink] (z10) -- (z21);
 \draw[-{Stealth},very thick,ink] (z21) -- (z31);
 \draw[-{Stealth},very thick,ink] (z31) -- (z42);
 \node[black!40,font=\small] at (1.3,-1) {$Z_{1,1}=\varnothing$};
\end{tikzpicture}
\end{minipage}
\caption{Left: the closed walk $1\to4\to2\to5\to1$ on the vertices
$1<\dots<6$, with every step drawn clockwise. The walk makes two turns, and its
two descents (red) are exactly the steps that pass the gap between the largest
and the smallest vertex. Rotating the order moves the gap but does not change the
number of turns. Right: the sets $Z_{i,j}$ after the root $v$ has been made the
largest vertex. Every walk from $v$ starts with a descent, so $N_c(v)=Z_{1,0}$.
After that each step offers two choices, and the proof of \cref{lem:weights}
follows a heaviest one (thick arrows).}
\label{fig:walks}
\end{figure}

Now fix a vertex $v$ and a colour $c$ that occurs at $v$. For $i\ge1$ and
$j\ge0$, let $Z_{i,j}=Z_{i,j}(v,c)$ be the set of endpoints of walks of colour
$c$ that start at $v$, have $i$ steps and have exactly $j$ ascents. Extending
such a walk by one step of colour $c$ adds an ascent or a descent, so
\begin{equation}\label{eq:trans}
 N_c(Z_{i,j})\subseteq Z_{i+1,j}\cup Z_{i+1,j+1}.
\end{equation}
The vertex $v$ itself may lie in some $Z_{i,j}$, for instance in $Z_{2,1}$. This
causes no problem below. If $v$ is the largest vertex, which can always be
achieved by a rotation (\cref{lem:rotation}), then every such walk starts with a
descent. In that case
\begin{equation}\label{eq:top}
 Z_{1,0}=N_c(v)\qquad\text{and}\qquad Z_{i,j}=\varnothing\ \text{ for }j\ge i.
\end{equation}

\begin{lemma}[Layers]\label{lem:layers}
Let the colouring be admissible, let $v$ be a vertex and let $c$ be a colour at
$v$. Write $a=a_c$, $b=b_c$ and $d=d_c$. For $1\le i\le b$ and every
$j$, the set $Z_{i,j}$ contains no increasing path of colour $c$ with $d$ edges.
Consequently, $Z_{i,j}$ is the union of $d$ sets that are $c$-free.
\end{lemma}

\begin{proof}
Suppose that $x_0<x_1<\dots<x_d$ lie in $Z_{i,j}$ and that every edge
$x_{s-1}x_s$ has colour $c$. Let $W_0$ and $W_d$ be walks of colour $c$ from $v$
to $x_0$ and to $x_d$, each with $i$ steps and $j$ ascents. Follow $W_0$ from $v$
to $x_0$, then the path $x_0\to x_1\to\dots\to x_d$, and then $W_d$ backwards
from $x_d$ to $v$. Reversing a walk exchanges its ascents and descents. So the
three pieces contribute as follows:
\[
\begin{array}{l|ccc|c}
 & v\to x_0 & x_0\to x_d & x_d\to v & \text{total}\\ \hline
 \text{ascents} & j & d & i-j & i+d\\
 \text{descents} & i-j & 0 & j & i
\end{array}
\]
Finally, go back and forth $b-i$ times along an edge of colour $c$ at $v$. Each
round trip adds one ascent and one descent. The result is a closed walk of colour $c$ with $b+d=a$ ascents and $b$ descents,
contradicting admissibility.

For the second assertion, let $\lambda(x)$ be the largest number of edges of an
increasing colour-$c$ path in $Z_{i,j}$ that ends at $x$. By the first part,
$0\le\lambda(x)\le d-1$. If $x<y$ in $Z_{i,j}$ are joined by an edge of colour
$c$, then $\lambda(y)>\lambda(x)$. Hence each of the $d$ sets
$\{x:\lambda(x)=s\}$ is $c$-free.
\end{proof}

The labelling $\lambda$ is the one used by Irving~\cite{Ir}, and it is also the
standard proof of Mirsky's theorem~\cite{Mi}. For $d=1$ the lemma says that each
$Z_{i,j}$ with $i\le b$ is itself $c$-free. This is~\cite[Lemma~2]{HLPP}, where
$j$ counts descents instead of ascents. The ball of radius $b$ around $v$ in
colour $c$ lies in $\{v\}\cup\bigcup_{1\le i\le b}\bigcup_jZ_{i,j}$. If $v$ is the
largest vertex, then by~\eqref{eq:top} only the $b(b+1)/2$ sets with $j<i$ can
be nonempty. So the ball is covered by at most $1+d\,b(b+1)/2$ sets that are
$c$-free, as claimed in the introduction.

\section{The weighted induction}\label{sec:weights}

For a vertex $x$ let $P(x)$ be its \emph{palette}, the set of colours of the
edges at $x$. We keep the pairs $(a_c,b_c)$ of \cref{sec:walks}. The total number
of colours plays no role in this section.

\begin{lemma}\label{lem:weights}
Let $F$ be a function from finite sets of colours to $[1,\infty)$ with
$F(\varnothing)=1$. For every colour $c$ and every integer $q\ge1$, let
$R_c(q)>1$ be a number that is nondecreasing in $q$. Suppose that
\begin{enumerate}[label=\textup{(W\arabic*)},leftmargin=3em]
\item\label{W1} $F(T)\ge R_c(\abs T)\,F(T\setminus\{c\})$ for every finite set
 $T$ of colours and every $c\in T$;
\item\label{W2} $R_c(1)\ge d_c+1$ for every colour $c$;
\item\label{W3} $R_c(q)\bigl(1-F(S)^{-1}\bigr)\bigl(R_c(q)-1\bigr)^{b_c-1}\ge
 2^{b_c-1}d_c^{\,b_c}\,q$ whenever $\abs S=q\ge2$ and $c\in S$.
\end{enumerate}
Then every admissible coloured ordered complete graph satisfies
$\sum_{x\in V}F(P(x))^{-1}\le1$.
\end{lemma}

Before the proof, here is what the conditions mean. Give each vertex $x$ the
weight $w(x)=1/F(P(x))$, so vertices that see few colours are heavy. By~\ref{W1},
a vertex that loses a colour $c$ from a palette of size at least $q$ becomes at
least $R_c(q)$ times heavier. In a minimal counterexample this yields two facts
about a $c$-free set $I$. It weighs at most $1/R$, and its colour-$c$
neighbourhood weighs more than $(R-1)$ times as much as $I$. By
\cref{lem:layers} both facts transfer to the sets $Z_{i,j}$, with a loss of
$d$. The second fact makes the weight grow by a factor $(R-1)/(2d)$ at each step
away from $v$, and the first caps it at $d/R$. Condition~\ref{W3} says that
$b-1$ steps, starting from the weight $(1-F(S)^{-1})/q$ of $N_c(v)$, already
reach the cap.

\begin{proof}
Suppose that the lemma fails, and choose a counterexample with as few vertices as
possible. Write $w(x)=1/F(P(x))$, $w(U)=\sum_{x\in U}w(x)$ and $W=w(V)>1$. A
single vertex has weight $1/F(\varnothing)=1$, so $\abs V\ge2$. By~\ref{W1}, $F$
is strictly increasing under inclusion. Hence, when we pass to an induced
subgraph, no weight decreases. Moreover, if $x$ loses a colour $c\in P(x)$, its
weight is multiplied by at least
$F(P(x))/F(P(x)\setminus\{c\})\ge R_c(\abs{P(x)})$.

Let $v$ be a vertex with $q=\abs{P(v)}$ as small as possible, and put $S=P(v)$.
Every other vertex is joined to $v$ by an edge with colour in $S$. So some
$c\in S$ satisfies
\begin{equation}\label{eq:start}
 w(N_c(v))\ge\frac{W-w(v)}q>\frac{1-F(S)^{-1}}q.
\end{equation}
Write $R=R_c(q)$, $b=b_c$ and $d=d_c$. Rotate the order so that $v$ becomes the
largest vertex, which is allowed by \cref{lem:rotation}, and let $Z_{i,j}$ be the
sets of \cref{sec:walks} for $v$ and~$c$. By~\eqref{eq:top}, $N_c(v)=Z_{1,0}$.

\smallskip\noindent\emph{Claim 1. Let $I$ be a nonempty $c$-free set of
vertices, each of which is incident with an edge of colour $c$. Then
$R\,w(I)\le1$ and $w(N_c(I))>(R-1)\,w(I)$.}

\smallskip
Every $x\in I$ has $\abs{P(x)}\ge q$. So $x$ becomes at least
$R_c(\abs{P(x)})\ge R$ times heavier when it loses the colour~$c$. First pass to
the subgraph induced by $I$. It is a proper subgraph: if $I=V$, then $I$ would
contain $v$ together with a colour-$c$ neighbour of $v$. In this subgraph every
vertex of $I$ has lost $c$, so minimality gives $R\,w(I)\le1$. Next delete the
set $N_c(I)$ instead. It is nonempty, and it is disjoint from $I$ because $I$ is
$c$-free. Every vertex of $I$ loses $c$, and no other weight decreases. So
minimality gives
\[
 1\ge W-w(N_c(I))+(R-1)\,w(I)>1-w(N_c(I))+(R-1)\,w(I).
\]

\smallskip\noindent\emph{Claim 2. If $1\le i\le b$ and $Z=Z_{i,j}$ is nonempty,
then $w(Z)\le d/R$ and $w(N_c(Z))>(R-1)\,w(Z)/d$.}

\smallskip
By \cref{lem:layers}, $Z$ is the union of $d$ sets that are $c$-free. Let $I$ be
a heaviest one, so that $w(I)\ge w(Z)/d$. Every vertex of $Z$ is the endpoint of
a walk of colour $c$, so Claim~1 applies to $I$. It gives $w(Z)\le d\,w(I)\le
d/R$ and $w(N_c(Z))\ge w(N_c(I))>(R-1)\,w(I)\ge(R-1)\,w(Z)/d$.

\smallskip
Now we reach a contradiction. If $q=1$, every vertex other than $v$ lies in
$N_c(v)=Z_{1,0}$. By~\ref{W1} we have $F(\{c\})\ge R_c(1)=R$. So Claim~2
and~\ref{W2} give
\[
 W=w(v)+w(Z_{1,0})\le\frac1R+\frac dR\le1,
\]
a contradiction. Suppose that $q\ge2$, and put $Y_1=Z_{1,0}=N_c(v)$. Let
$1\le i<b$, and suppose we have found a nonempty set $Y_i=Z_{i,j}$. By
\eqref{eq:trans} and Claim~2,
\[
 w(Z_{i+1,j})+w(Z_{i+1,j+1})\ge w(N_c(Y_i))>\frac{R-1}d\,w(Y_i).
\]
So one of these two sets, call it $Y_{i+1}$, satisfies
$w(Y_{i+1})>\frac{R-1}{2d}\,w(Y_i)$. After $b-1$ steps, \eqref{eq:start}
and~\ref{W3} give
\[
 w(Y_b)>\Bigl(\frac{R-1}{2d}\Bigr)^{b-1}\frac{1-F(S)^{-1}}q\ge\frac dR,
\]
which contradicts Claim~2 for $Y_b$.
\end{proof}

\begin{corollary}\label{cor:count}
Assume the hypotheses of \cref{lem:weights}, and let $\varphi\colon[N]\to[k]$ be
a colouring such that $\varphi^{-1}(c)$ contains no solution of $\Eq_{a_c,b_c}$
for every $c\in[k]$. Then $N+1\le F([k])$.
\end{corollary}

\begin{proof}
By \cref{lem:arith} the difference colouring of $\{0,1,\dots,N\}$ is admissible.
Every palette is contained in $[k]$ and $F$ is increasing, so each of the $N+1$
vertices has weight at least $1/F([k])$. Now apply \cref{lem:weights}.
\end{proof}

\section{Choosing the weights}\label{sec:proofs}

\subsection{Proof of \texorpdfstring{\cref{thm:mixed}}{Theorem 1.3}}

Define $F(\varnothing)=1$ and, recursively,
$F(T)=\max_{c\in T}\rho_c(\abs T)\,F(T\setminus\{c\})$ for nonempty
$T\subseteq[k]$. Let $R_c(q)=\rho_c(q)$. Each $\rho_c$ is nondecreasing, because
$\rho_c(1)=1+d_c<1+2d_c=\rho_c(2)$. Condition~\ref{W1} holds by definition,
and~\ref{W2} holds because $\rho_c(1)=1+d_c$. For~\ref{W3}, let $\abs S=q\ge2$
and $c\in S$, and write $R=\rho_c(q)$. Then
$(R-1)^{b_c}=2^{b_c-1}d_c^{\,b_c}q$. So~\ref{W3} is equivalent to
$R(1-F(S)^{-1})\ge R-1$, that is, to $F(S)\ge R$. This follows from~\ref{W1},
since $F(S\setminus\{c\})\ge1$. By \cref{cor:count}, $N+1\le F([k])$. Unfolding
the recursion shows that $F([k])$ is the maximum in \cref{thm:mixed}.
\qed

\medskip
If all the pairs $(a_c,b_c)$ equal $(a,b)$, then $\rho_c$ does not depend on $c$,
and $F([k])=(d+1)\prod_{q=2}^k(1+Cq^{1/b})$. So every $k$-colouring of $[N]$ with
$N\ge F([k])$ contains a monochromatic solution of $\Eq_{a,b}$. This
proves~\eqref{eq:product}.

\subsection{A sharper choice, and Irving's theorem}\label{sec:sharp}

For a common pair $(a,b)$ we can do better by making~\ref{W3} an equality. Recall
that $C^b=2^{b-1}d^b$. Put $F_0=1$ and $R_1=F_1=d+1$. For $q\ge2$, let $R_q>1$
and $F_q$ be given by
\begin{equation}\label{eq:root}
 \Bigl(R_q-\frac1{F_{q-1}}\Bigr)\bigl(R_q-1\bigr)^{b-1}=C^b\,q,\qquad
 F_q=R_qF_{q-1}.
\end{equation}
Write $\Phi_q(R)$ for the left-hand side. It is strictly increasing for $R>1$,
smaller than $C^bq$ at $R=1$, and unbounded. So $R_q$ is well defined.

\begin{lemma}\label{lem:roots}
The sequence $(R_q)_{q\ge1}$ is nondecreasing, and $Cq^{1/b}<R_q\le1+Cq^{1/b}$
for $q\ge2$.
\end{lemma}

\begin{proof}
Since $\Phi_q$ is increasing, it suffices for the first claim to show that
$\Phi_q(R_{q-1})\le C^bq$. For $q=2$ we have
$\Phi_2(d+1)<(d+1)\,d^{b-1}\le2d^b\le2C^b$. Let $q\ge3$, and assume that
$R_1\le\dots\le R_{q-1}$. Then $F_{q-1}\ge2^{q-1}\ge q$, because $R_1=d+1\ge2$.
Using $R_{q-1}-1/F_{q-2}=(F_{q-1}-1)/F_{q-2}$, we get
\[
 \Phi_q(R_{q-1})=\Phi_{q-1}(R_{q-1})\,
 \frac{R_{q-1}-1/F_{q-1}}{R_{q-1}-1/F_{q-2}}
 \le C^b(q-1)\Bigl(1+\frac1{F_{q-1}-1}\Bigr)\le C^bq.
\]
For the second claim, put $x=Cq^{1/b}>1$. Then
$\Phi_q(x)<x\cdot x^{b-1}=C^bq\le(1+x-1/F_{q-1})\,x^{b-1}=\Phi_q(1+x)$.
\end{proof}

By \cref{lem:roots}, the choice $F(S)=F_{\abs S}$ and $R_c(q)=R_q$
satisfies~\ref{W1} and~\ref{W2}. It also satisfies~\ref{W3} with equality, since
$R_q(1-1/F_q)=R_q-1/F_{q-1}$. By \cref{cor:count},
\begin{equation}\label{eq:Fk}
 S_{a,b}(k)\le F_k\qquad\text{for all }k\ge1.
\end{equation}
The bound $R_q\le1+Cq^{1/b}$ recovers~\eqref{eq:product}.

\paragraph{The case $b=1$.}
Here $C=d$, and~\eqref{eq:root} reads $R_q=dq+1/F_{q-1}$, that is,
$F_q=1+dq\,F_{q-1}$. Hence
\[
 F_k=\sum_{j=0}^k\frac{d^j\,k!}{(k-j)!}=\bigl\lfloor d^k\,k!\,\eu^{1/d}\bigr\rfloor.
\]
The last equality holds because the omitted tail
$d^k\,k!\sum_{i>k}d^{-i}/i!$ is smaller than $1$. By~\eqref{eq:Fk} this is
Irving's theorem~\cite{Ir}, and for $d=1$ it is Schur's bound
$\lfloor\eu\,k!\rfloor$.

\paragraph{Proof of~\eqref{eq:asymp}.}
Let $b\ge2$, and write $x_q=Cq^{1/b}$ and $u_q=1/F_{q-1}\le2^{1-q}$. By
\cref{lem:roots}, $R_q=x_q+O(1)$. Taking logarithms in~\eqref{eq:root} gives
\[
 b\log R_q=b\log x_q-\log\Bigl(1-\frac{u_q}{R_q}\Bigr)
  -(b-1)\log\Bigl(1-\frac1{R_q}\Bigr)
 =b\log x_q+\frac{b-1}{x_q}+O\bigl(x_q^{-2}+u_q\bigr).
\]
We sum over $2\le q\le k$. We use $\sum_{q\le k}q^{-1/b}=\frac b{b-1}k^{1-1/b}+O(1)$,
the bound $\sum_{q\le k}q^{-2/b}=O(1+k^{1-2/b})$ for $b\ge3$, and $\sum_q u_q=O(1)$.
This gives
\[
 \log F_k=k\log C+\tfrac1b\log k!+\frac{k^{1-1/b}}C+O\bigl(1+k^{1-2/b}\bigr).
\]
For $b=2$ the error term $O(x_q^{-2})$ would only give $O(\log k)$. In that
case, however, \eqref{eq:root} is a quadratic equation, with root
\[
 R_q=\frac{1+u_q}2+\sqrt{x_q^2+\frac{(1-u_q)^2}4}.
\]
Expanding gives $\log R_q=\log x_q+\frac1{2x_q}+O(x_q^{-3}+u_q)$, because the terms
of order $x_q^{-2}$ cancel. So the error is $O(1)$. Together with~\eqref{eq:Fk},
this proves~\eqref{eq:asymp} and completes the proof of \cref{thm:main}.
\qed

\section{Two scales}\label{sec:dilation}

\subsection{A random ordering lemma}

The following form of Shearer's random ordering argument lets us use translates
in place of neighbourhoods.

\begin{lemma}\label{lem:ordering}
Let $G$ be a graph on a finite set $X$, and let $(I_j)_{j\in J}$ be a finite
family of independent sets of $G$. For $x\in X$ put $J(x)=\{j\in J:x\in I_j\}$
and $J^*(x)=\bigcup_{y\in N[x]}J(y)$, where $N[x]$ is the closed neighbourhood of
$x$. Then
\[
 \alpha(G)\ge\sum_{x\in X}\frac{\abs{J(x)}}{\abs{J^*(x)}},
\]
where terms with $J^*(x)=\varnothing$ are read as zero.
\end{lemma}

\begin{proof}
Order $J$ uniformly at random, and keep $x$ if $J^*(x)\ne\varnothing$ and the
first element of $J^*(x)$ lies in $J(x)$. This happens with probability
$\abs{J(x)}/\abs{J^*(x)}$. Let $x$ and $y$ be adjacent. Then
$J(x)\cap J(y)=\varnothing$, since no $I_j$ contains both, and
$J(x)\cup J(y)\subseteq J^*(x)\cap J^*(y)$. Suppose both were kept. The first
element of $J^*(x)$ lies in $J(x)\subseteq J^*(y)$, so it does not precede the
first element of $J^*(y)$. By symmetry, the two first elements coincide. This
contradicts $J(x)\cap J(y)=\varnothing$. So the kept vertices form an independent
set, and its expected size is the right-hand side.
\end{proof}

For a triangle-free graph $G$, take the open neighbourhoods $N(j)$, $j\in X$, as
the sets $I_j$. Then $J(x)=N(x)$, and $J^*(x)$ is the closed ball $B_2(x)$ of
radius two around $x$ whenever $x$ is not isolated. So \cref{lem:ordering} gives
Shearer's inequality $\alpha(G)\ge\sum_x\abs{N(x)}/\abs{B_2(x)}$~\cite[Lemma~1]{Sh},
which is the tool used in~\cite{Ko}.

\subsection{The two-scale lemma}

Fix an integer $t\ge2$ and a colouring $\varphi\colon[N]\to[k]$ with no
monochromatic solution of $\Dt$. Write $A_i=\varphi^{-1}(i)$ and
$L=\lfloor N/t\rfloor$. For $X\subseteq\{0,1,\dots,L\}$ and $i\in[k]$, let
$\Gone_i[X]$ be the graph on $X$ in which $x\sim y$ whenever $\abs{x-y}\in A_i$.
Let $\Gt_i[X]$ be the graph on $X$ in which $x\sim y$ whenever
$t\abs{x-y}\in A_i$. We have $1\le\abs{x-y}\le L$ and $t\abs{x-y}\le N$. So every
pair of distinct elements of $X$ is an edge of exactly one graph $\Gone_i[X]$ and
of exactly one graph $\Gt_i[X]$. We call these two colours $i$ the \emph{first
label} and the \emph{second label} of the pair. Putting $u=v$ in $\Dt$ shows that
every $A_i$ is sum-free, so all these graphs are triangle-free. Writing $\Dt$ as
$x=(z-y)+t(u-v)$ shows that
\begin{equation}\label{eq:missing}
 A_i\cap\bigl((A_i-A_i)+t\cdot(A_i-A_i)\bigr)=\varnothing,
\end{equation}
where $t\cdot B=\{tb:b\in B\}$.

\begin{lemma}\label{lem:twoscales}
For every $X\subseteq\{0,1,\dots,L\}$ and every colour $i$,
\[
 e\bigl(\Gone_i[X]\bigr)\le3\,\alpha\bigl(\Gt_i[X]\bigr)^2.
\]
\end{lemma}

In words, a colour that occurs often at scale $1$ has a large independent set at
scale $t$. The translates of $A_i$ are independent at scale $t$, by
\eqref{eq:missing}. Seen from a vertex $x$ and its neighbours at scale $t$, the
translates that matter fall into three groups. Each group is itself independent
at scale $t$.

\begin{proof}
Write $A=A_i$, $G=\Gt_i[X]$ and $\alpha=\alpha(G)$. We may assume
$X\ne\varnothing$. For $j\in X$ let $I_j=(j+A)\cap X$. If two elements $j+a$ and
$j+a'$ of $I_j$ were adjacent in $G$, then $t\abs{a-a'}\in A$, contrary
to~\eqref{eq:missing}. So each $I_j$ is independent in $G$. In
\cref{lem:ordering} we have $J(x)=(x-A)\cap X$. So $\abs{J(x)}$ is the number of
edges of $\Gone_i[X]$ joining $x$ to smaller vertices, and
$\sum_x\abs{J(x)}=e(\Gone_i[X])$.

Now fix $x$. Its closed neighbourhood in $G$ consists of $x$ and some points
$x\pm a/t$ with $a\in A$ and $t\mid a$. Hence $J^*(x)$ is contained in the union
of the three sets
\[
 (x-A)\cap X,\qquad(x-A+A/t)\cap X,\qquad(x-A-A/t)\cap X,
\]
where $A/t=\{a/t:a\in A,\ t\mid a\}$. If $j$ and $j'$ lie in the same one of
these sets, then $t(j-j')\in t\cdot(A-A)+(A-A)$. This set is symmetric about $0$,
so by~\eqref{eq:missing} we have $t\abs{j-j'}\notin A$, and $j$, $j'$ are not
adjacent in $G$. So each of the three sets is independent in $G$, and
$\abs{J^*(x)}\le3\alpha$. Now \cref{lem:ordering} gives
$\alpha\ge e(\Gone_i[X])/(3\alpha)$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:dilation}}{Theorem 1.4}}

In Schur's argument each colour is removed once, at a cost of about $k$. Here
every colour must disappear at both scales. Removing colour $i$ at scale $t$ is
cheap when $i$ is common at scale $1$, by \cref{lem:twoscales}. Some colours have
already been removed at scale $t$ but are still present at scale $1$. When these
colours carry most pairs, we remove one of them at scale $1$ by Schur's step. The
cost is proportional to the number of such colours, and we keep that number
small. At the end, only the colours still present at scale $t$ matter, and
Schur's bound for them is about $(k-g)!$, where $g$ is the number of removals at
scale $t$. Each removal at scale $t$ therefore gains a factor of order $\sqrt k$
over Schur's argument.

\begin{proof}[Proof of \cref{thm:dilation}]
Let $\varphi\colon[N]\to[k]$ have no monochromatic solution of $\Dt$. We show
that $N<t\cdot k!\cdot k^{-\sqrt k/250}$ when $k$ is large. We use the notation
of the previous subsection. Put $B=\lfloor\sqrt k/100\rfloor$ and
$g_0=\lfloor k/2\rfloor$, and assume $k\ge10^4$, so that $B\ge1$.

We run a process whose state is a triple $(X,\Pi_1,\Pi_t)$, where
$X\subseteq\{0,1,\dots,L\}$ is nonempty and $\Pi_t\subseteq\Pi_1\subseteq[k]$.
The state satisfies the following condition.
\begin{equation}\label{eq:state}
 \text{Every pair in $X$ has its first label in $\Pi_1$ and its second label in $\Pi_t$.}
\end{equation}
Initially $X=\{0,1,\dots,L\}$ and $\Pi_1=\Pi_t=[k]$. Let $g$ and $h$ be the
numbers of steps of the two types below performed so far, and let
$\beta=\abs{\Pi_1\setminus\Pi_t}=g-h$. While $\beta<B$ and $g<g_0$, write
$s=\abs X$ and perform one step.

\smallskip\noindent\emph{Type 1.} If $s=1$, delete an arbitrary colour from
$\Pi_t$. Suppose $s\ge2$ and at least half of the pairs in $X$ have their first
label in $\Pi_t$. There are $s(s-1)/2\ge s^2/4$ pairs, so some $i\in\Pi_t$ is the
first label of at least $s^2/(8k)$ pairs. By \cref{lem:twoscales}, $\Gt_i[X]$ has
an independent set $X'$ with $\abs{X'}\ge s/\sqrt{24k}\ge s/(5\sqrt k)$. Replace
$X$ by $X'$ and delete $i$ from $\Pi_t$. This preserves~\eqref{eq:state}, since
no pair in $X'$ has second label $i$.

\smallskip\noindent\emph{Type 2.} Otherwise $s\ge2$, and more than half of the
pairs have their first label in $\Pi_1\setminus\Pi_t$, a set of $\beta<B$
colours. So some $i\in\Pi_1\setminus\Pi_t$ is the first label of at least
$s^2/(8\beta)$ pairs. The graph $\Gone_i[X]$ is triangle-free. So the
neighbourhood $X'$ of a vertex of maximum degree is independent in it, and
$\abs{X'}\ge2e(\Gone_i[X])/s\ge s/(4B)$. Replace $X$ by $X'$ and delete $i$ from
$\Pi_1$. This preserves~\eqref{eq:state}, because $i\notin\Pi_t$.

\smallskip
A step of type~1 increases $\beta$ by one, and a step of type~2 decreases it by
one. Since $h\le g<g_0$, the process stops after at most $k$ steps, with
$\beta=B$ or $g=g_0$. Let $(X,\Pi_1,\Pi_t)$ be the final state. By
\eqref{eq:state}, the triangle-free graphs $\Gt_i[X]$ with $i\in\Pi_t$ cover all
pairs of $X$. So Schur's argument~\cite{Sc,GG} gives
$\abs X\le\eu\,\abs{\Pi_t}!=\eu\,(k-g)!$. A step of type~1 shrinks $X$ by a factor
of at most $5\sqrt k$, and a step of type~2 by at most $4B$. The initial set has
$L+1>N/t$ elements, so
\[
 \frac Nt<(5\sqrt k)^g\,(4B)^h\,\eu\,(k-g)!.
\]
Since $g\le k/2$, we have $(k-g)!\le k!\,(2/k)^g$. With $g=\beta+h$ this gives
\begin{equation}\label{eq:final}
 \frac N{t\,k!}<\eu\Bigl(\frac{10}{\sqrt k}\Bigr)^{g}(4B)^h
 =\eu\Bigl(\frac{10}{\sqrt k}\Bigr)^{\beta}\Bigl(\frac{40B}{\sqrt k}\Bigr)^{h},
 \qquad\frac{40B}{\sqrt k}\le\frac25.
\end{equation}
If the process stopped with $\beta=B$, then~\eqref{eq:final} gives
$N/(t\,k!)<\eu\,(10/\sqrt k)^B=k^{-(1/200-o(1))\sqrt k}$. Otherwise $g=g_0$ and
$h=g_0-\beta\ge k/2-B$. Then~\eqref{eq:final} gives
$N/(t\,k!)<\eu\,(2/5)^{k/2-B}=\eu^{-\Omega(k)}$. In both cases
$N<t\cdot k!\cdot k^{-\sqrt k/250}$ for $k\ge k_0$.
\end{proof}

\section{An obstruction at distance two}\label{sec:obstruction}

We now prove \cref{prop:obstruction}. The first step encodes any graph of girth
at least five as a distance graph.

\begin{lemma}\label{lem:encode}
Let $t\ge2$, let $H$ be a graph on $\{0,1,\dots,\ell-1\}$ with no cycles of
length three or four, and let $M\ge2t+4$ be an integer. Put
\[
 X=\{M^i:0\le i<\ell\},\qquad A=\{M^j-M^i:\ i<j,\ ij\in E(H)\}\subseteq[M^\ell].
\]
Then $A$ contains no solution of $x+y=z+t(u-v)$ and no solution of
$x+y+2z=u+v$. Moreover, $M^i\mapsto i$ is an isomorphism from $G_A[X]$ onto~$H$.
\end{lemma}

\begin{proof}
Let $\mathbf e_0,\dots,\mathbf e_{\ell-1}$ be the standard basis of $\Z^\ell$,
and for an edge $ij$ with $i<j$ put $\mathbf w_{ij}=\mathbf e_j-\mathbf e_i$.
Suppose $\sum_ic_iM^i=0$ with integers $\abs{c_i}<M$. Reducing modulo $M$ gives
$c_0=0$. Dividing by $M$ and repeating shows that all $c_i$ vanish. Each relation
considered below has the form $\sum_r\lambda_ra_r=0$ with $a_r\in A$ and
$\sum_r\abs{\lambda_r}\le2t+3$. This holds for $x+y-z-t(u-v)$, for $x+y+2z-u-v$
because $t\ge2$, and for a difference of two elements. Once every element is
expanded as $M^j-M^i$, each power of $M$ has a coefficient of absolute value at
most $2t+3<M$. So each relation remains true when every $M^i$ is replaced
by~$\mathbf e_i$. In
particular, distinct edges give distinct elements of $A$. Hence
$M^j-M^i\in A$ if and only if $ij\in E(H)$, which is the isomorphism.

We use the following fact about a forest $T$. If
$\sum_{e\in T}\lambda_e\mathbf w_e\equiv\mathbf0\pmod q$ coordinatewise, then
$q\mid\lambda_e$ for every $e$. Indeed, the coordinate of a leaf involves only
the edge at that leaf, and we may remove leaves one at a time.

Suppose that $x+y=z+t(u-v)$ in $A$. The edges corresponding to $x,y,z$ are at
most three edges of $H$, so they form a forest. Collecting equal edges, we can
write $x+y-z$ as $\sum\lambda_e\mathbf w_e$ with $\sum\lambda_e=1$. This vector
equals $t(u-v)\equiv\mathbf0\pmod t$. So $t$ divides every $\lambda_e$, and hence
divides $\sum\lambda_e=1$, a contradiction.

Suppose that $x+y+2z=u+v$ in $A$. The edges corresponding to $u,v,x,y$ are at
most four edges of $H$, so they form a forest. Write
$u+v-x-y=\sum\lambda_e\mathbf w_e$. This vector equals
$2z\equiv\mathbf0\pmod2$, so every $\lambda_e$ is even. Moreover
$\sum\lambda_e=0$, and the positive coefficients come from $u$ and $v$, so they
sum to at most two. Hence either all $\lambda_e$ vanish, or
$u+v-x-y=2(\mathbf w_e-\mathbf w_f)$ for two distinct edges $e,f$. In the first
case $2z=\mathbf0$, which is absurd. In the second case
$\mathbf w_e=\mathbf w_f+\mathbf w_g$, where $g$ is the edge corresponding to
$z$. Clearly $g\ne e,f$. Since $\mathbf w_e$ has only two nonzero coordinates,
the edges $f$ and $g$ share an endpoint, and its coordinate cancels. So $f$ and
$g$ form a path $i'j'j''$ with $i'<j'<j''$, and
$\mathbf w_f+\mathbf w_g=\mathbf e_{j''}-\mathbf e_{i'}$. Hence $e=i'j''$, and
$e,f,g$ form a triangle, a contradiction.
\end{proof}

\begin{lemma}\label{lem:graph}
For every $\delta>0$ there is a graph $H$ of girth at least five with a vertex at
distance at most two from all other vertices, such that
$\alpha(H)<\delta\abs{V(H)}$.
\end{lemma}

\begin{proof}
We follow Erd\H{o}s~\cite{Er}. Let $m$ be large, put $p=m^{-4/5}$ and
$\Delta=m^{1/3}$, and consider the random graph $G(m,p)$. The expected number of
cycles of length three or four is at most $m^3p^3+m^4p^4\le2m^{4/5}$. The
expected number of vertices of degree greater than $\Delta$ is at most
$m\cdot mp/\Delta=m^{13/15}$. With $r=\lceil m^{9/10}\rceil$, the expected number
of independent sets of size $r$ is at most
$m^r\exp\bigl(-p\binom r2\bigr)=o(1)$. By Markov's inequality, some outcome has
at most $m^{0.9}$ short cycles, at most $m^{0.9}$ vertices of degree greater than
$\Delta$, and no independent set of size $r$. Delete those vertices of high
degree, and one vertex from each cycle of length three or four. The resulting
graph $G'$ has girth at least five, maximum degree at most $\Delta$,
$\alpha(G')<r$ and at least $m-2m^{0.9}$ vertices.

The square of $G'$ has maximum degree at most $\Delta^2$. So the vertex set of
$G'$ splits into at most $\Delta^2+1$ classes, each consisting of vertices at
pairwise distance at least three in $G'$. For each class add a new vertex joined
to all members of the class. Then add one more vertex $v$, joined to all these
new vertices. Every vertex is now at distance at most two from $v$. A cycle of
length at most four through $v$ would need an old vertex adjacent to two new
vertices, which is impossible since the classes are disjoint. A cycle of length
at most four through a new vertex other than $v$ would join two members of a
class by a path of length at most two in $G'$. So the new graph $H$ has girth at
least five. Moreover $\alpha(H)\le\alpha(G')+\Delta^2+2=o(m)$, while
$\abs{V(H)}\ge m-2m^{0.9}$.
\end{proof}

\begin{proof}[Proof of \cref{prop:obstruction}]
Take $H$ from \cref{lem:graph}, label its vertices $0,1,\dots,\ell-1$, put
$M=2t+4$ and $N=M^\ell$, and define $X$ and $A$ as in \cref{lem:encode}. Then
$A\subseteq[N]$, $X\subseteq\{0,1,\dots,N\}$, and $G_A[X]\cong H$.
\end{proof}

\section*{Use of AI}

This paper was prepared with substantial help of AI. Based on the notes and conversatios with the author, an AI model suggested arguments, wrote down proofs and checked them.

\end{document}